\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Deterministic Communication Complexity: Combinatorial Rectangles, Fooling Sets, $\mathbb{F}_2$-Rank, and Exact Lower Bounds in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{CommComplexity.lean}, namespace \texttt{CommComplexity}) establishing the core lower-bound techniques and exact deterministic communication complexities for classical Boolean functions. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) exact natural-number ceiling and floor base-2 logarithms (\texttt{clog2}, \texttt{floorLog2}), finite XOR and integer sum libraries, discrete Cauchy--Schwarz over $\mathbb{Z}$, duplicate-free enumeration of $\{0,1\}^n$, and Boolean character orthogonality; (ii) two-party deterministic binary protocol trees, communication cost (depth), swap and negation invariances, combinatorial rectangles, and the leaf-partition theorem showing every protocol induces a monochromatic rectangle partition of size at most $2^d$; (iii) rectangle-number lower bounds ($R(f) \le 2^{\mathrm{cc}(f)}$, $R_0(f) + R_1(f) \le 2^{\mathrm{cc}(f)}$), universal $(n+1)$-bit two-party and $n$-bit one-way protocols, and the distinct-rows bound for one-way protocols; (iv) fooling-set lower bounds ($|F| \le R^b(f)$, $|F| \le 2^{\mathrm{cc}(f)}$, $\lceil \log_2 |F| \rceil \le \mathrm{cc}(f)$), together with the sharpened bound $|F| + 1 \le 2^{\mathrm{cc}(f)}$ when a $(\neg b)$-witness exists; (v) exact $(n+1)$-bit two-party ($n \ge 1$) and $n$-bit one-way communication complexities for Equality ($\mathrm{EQ}_n$), Greater-Than ($\mathrm{GT}_n$), and Set Disjointness ($\mathrm{DISJ}_n$); and (vi) the $\mathbb{F}_2$-rank lower bound proved via a self-contained finite Steinitz exchange lemma over $\mathbb{F}_2$, full $\mathbb{F}_2$-rank proofs for $\mathrm{EQ}_n$ and $\mathrm{DISJ}_n$ (size $2^n$), Lindsey's lemma ($|A||B| \le 2^n$) for Inner Product mod~2 ($\mathrm{IP}_n$), the exact complexity $\mathrm{cc}(\mathrm{IP}_n) = n + 1$ ($n \ge 1$), and the exponential separation $\mathrm{rank}_{\mathbb{F}_2}(\mathrm{IP}_n) \le n < 2^n + 1 \le R(\mathrm{IP}_n)$. All 44 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (40 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 3 using \texttt{propext} and \texttt{Quot.sound}; and 1 axiom-free).
\end{abstract}

\noindent\textbf{MSC2020:} 68Q15, 68Q25.\\
\textbf{Keywords:} communication complexity, combinatorial rectangles, fooling sets, rank method, Lindsey's lemma, inner product mod 2, set disjointness, equality, Lean~4 formalization.

\section{Introduction}

Deterministic two-party communication complexity, introduced by Yao \cite{yao1979}, measures the minimum number of bits that Alice (holding $x \in X$) and Bob (holding $y \in Y$) must exchange in the worst case to evaluate a Boolean function $f : X \times Y \to \{0,1\}$ \cite{kushilevitz1997,rao2020}. Its foundational framework translates protocol trees into monochromatic partitions of the communication matrix $M_f$ by combinatorial rectangles, enabling lower bounds via fooling sets, linear-algebraic rank over $\mathbb{F}_2$, and spectral/discrepancy arguments such as Lindsey's lemma.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{CommComplexity.lean}, namespace \texttt{CommComplexity}, 2{,}366 lines, 104{,}383 bytes). Every definition, helper lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib imports, no \texttt{sorry}, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 44 declarations are archived in \texttt{anc/verification.log}.

\section{Preliminaries: Logarithms, Binary Vectors, and Character Orthogonality}

To avoid real-valued analysis dependencies, Section~1 of \texttt{CommComplexity.lean} defines exact natural-number base-2 logarithms by well-founded recursion:
\begin{align*}
\mathrm{clog2}(m) &:= \begin{cases} 0 & m \le 1,\\ 1 + \mathrm{clog2}(\lfloor (m+1)/2 \rfloor) & m > 1, \end{cases}\\
\mathrm{floorLog2}(m) &:= \begin{cases} 0 & m \le 1,\\ 1 + \mathrm{floorLog2}(\lfloor m/2 \rfloor) & m > 1. \end{cases}
\end{align*}
We prove the exact Galois characterization $m \le 2^{\mathrm{clog2}(m)}$ (\texttt{le\_two\_pow\_clog2}) and $m \le 2^d \implies \mathrm{clog2}(m) \le d$ (\texttt{clog2\_le\_of\_le\_two\_pow}), exact evaluations $\mathrm{clog2}(2^k) = k$ (\texttt{clog2\_two\_pow}) and $\mathrm{clog2}(2^k + 1) = k + 1$ (\texttt{clog2\_two\_pow\_succ}), as well as $\mathrm{floorLog2}(m) \le \mathrm{clog2}(m)$ and $2^{\mathrm{floorLog2}(m)} \le m$ for $m \ge 1$ (\texttt{floorLog2\_le\_of\_le\_two\_pow}, \texttt{two\_pow\_floorLog2\_le}).

We also build self-contained list summation libraries over $\mathbb{N}$ (\texttt{listSum}) and $\mathbb{Z}$ (\texttt{listSumInt}), proving linearity, order exchange (\texttt{listSumInt\_swap}), nonnegativity, subset monotonicity (\texttt{listSumInt\_le\_of\_subset}), and the discrete Cauchy--Schwarz inequality over $\mathbb{Z}$ (\texttt{cauchy\_schwarz\_int}):
\[
\left(\sum_{x \in l} f(x)\right)^2 \le |l| \sum_{x \in l} f(x)^2.
\]
Binary vectors $\mathrm{BVec}(n) := \mathrm{Fin}\,n \to \mathrm{Bool}$ are equipped with constructive decidable equality (\texttt{instDecidableEqBVec}), a duplicate-free enumeration \texttt{allBVecs n} of length $2^n$ (\texttt{length\_allBVecs}, \texttt{mem\_allBVecs}, \texttt{nodup\_allBVecs}), the injective binary encoding \texttt{bvecToNat}, bitwise complement \texttt{bnot}, zero vector \texttt{bzero}, bitwise XOR \texttt{bxor}, unit vectors \texttt{bunit}, and the $\mathbb{F}_2$ inner product $u \cdot v := \bigoplus_{i \in \mathrm{Fin}\,n} (u_i \land v_i)$ (\texttt{bdot}). Setting $\chi(b) := (-1)^b \in \mathbb{Z}$ (\texttt{signChar}), induction on $n$ establishes full Boolean character orthogonality (\texttt{bvec\_char\_orthog}):
\[
\sum_{a \in \{0,1\}^n} \chi(a \cdot w) = \begin{cases} 2^n & \text{if } w = 0^n,\\ 0 & \text{if } w \ne 0^n. \end{cases}
\]
We also prove the injection cardinality bound \texttt{length\_le\_of\_injOn} for duplicate-free lists by repeated erasure.

\section{Protocol Trees, Combinatorial Rectangles, and Universal Protocols}

A two-party deterministic binary communication protocol \texttt{Protocol X Y} is an inductive binary tree whose internal nodes are labeled either by an Alice message bit $s : X \to \mathrm{Bool}$ or a Bob message bit $s : Y \to \mathrm{Bool}$, and whose leaves output a Boolean value. We define evaluation \texttt{eval}, worst-case communication cost (tree depth) \texttt{depth}, total leaf count \texttt{leafCount}, and $b$-labeled leaf count \texttt{rectCountFor b} (with abbreviations \texttt{rectCountTrue} and \texttt{rectCountFalse}). We prove:
\begin{itemize}
\item $\mathrm{leafCount}(p) = \mathrm{rectCountFalse}(p) + \mathrm{rectCountTrue}(p)$ (\texttt{leafCount\_eq\_sum}),
\item $\mathrm{leafCount}(p) \le 2^{\mathrm{depth}(p)}$ (\texttt{leafCount\_le\_two\_pow\_depth}),
\item Alice/Bob symmetry (\texttt{swap\_eval}, \texttt{swap\_depth}) and output negation invariance (\texttt{negate\_eval}, \texttt{negate\_depth}).
\end{itemize}

A \emph{combinatorial rectangle} is a pair of predicates $R = (A, B)$ with $A : X \to \mathrm{Prop}$ and $B : Y \to \mathrm{Prop}$ (\texttt{Rect X Y}). It is \emph{$b$-monochromatic} for $f$ if $f(x, y) = b$ for all $(x, y) \in A \times B$ (\texttt{Rect.isMonochromatic}), satisfying the cross property: $(x_1, y_1), (x_2, y_2) \in R$ implies $f(x_1, y_2) = f(x_2, y_1) = b$ (\texttt{mono\_rect\_cross\_eq}).

By recursively restricting the ambient rectangle $R$ at each Alice/Bob node (\texttt{Protocol.leavesIn}), every protocol $p$ yields a list \texttt{p.leaves} of labeled rectangles.

\begin{theorem}[Leaf-Partition Theorem]
Let $p$ be a deterministic protocol computing $f : X \times Y \to \mathrm{Bool}$.
\begin{enumerate}
\item \texttt{p.leaves} is a pairwise disjoint partition of $X \times Y$ into $\mathrm{leafCount}(p)$ monochromatic rectangles consistent with $f$ (\texttt{protocol\_induces\_rect\_partition}, \texttt{Protocol.leavesIn\_pairwise\_disjoint}).
\item For each $b \in \{\mathrm{false}, \mathrm{true}\}$, \texttt{p.leavesFor b} is a $b$-monochromatic cover of size $\mathrm{rectCountFor}(b, p)$ (\texttt{protocol\_induces\_mono\_cover}).
\item If every monochromatic partition of $f$ has size at least $R$, then $R \le 2^{\mathrm{depth}(p)}$ and $\mathrm{clog2}(R) \le \mathrm{depth}(p)$ (\texttt{rect\_partition\_lower\_bound}, \texttt{clog2\_rect\_partition\_lower\_bound}).
\item If every $0$-cover has size $\ge R_0$ and every $1$-cover has size $\ge R_1$, then $R_0 + R_1 \le 2^{\mathrm{depth}(p)}$ (\texttt{rect\_covers\_lower\_bound}).
\end{enumerate}
\end{theorem}

For upper bounds, we construct a decision tree \texttt{aliceSendTree} in which Alice transmits her entire $n$-bit input and Bob replies with $f(x, y)$, yielding \texttt{universalProtocol} of exact depth $n + 1$ computing any $f : \mathrm{BVec}(n) \times Y \to \mathrm{Bool}$ (\texttt{universalProtocol\_computes}, \texttt{universalProtocol\_depth}). We also formalize $k$-bit one-way protocols \texttt{OneWayProtocol X Y k} (where Alice sends $k$ bits and Bob outputs the answer), construct \texttt{universalOneWay} of cost $n$ bits, and prove the distinct-rows lower bound: any duplicate-free list of $m$ pairwise distinct rows forces $m \le 2^k$ (\texttt{oneWay\_distinct\_rows\_le}).

\section{Fooling Sets and Exact Complexities of \texorpdfstring{$\mathrm{EQ}_n$, $\mathrm{GT}_n$, and $\mathrm{DISJ}_n$}{EQ\_n, GT\_n, and DISJ\_n}}

\begin{definition}[Fooling Set]
A duplicate-free list $F \subseteq X \times Y$ is a \emph{$b$-fooling set} for $f$ (\texttt{IsFoolingSet f b F}) if $f(x, y) = b$ for every $(x, y) \in F$, and for all distinct $(x_1, y_1), (x_2, y_2) \in F$, either $f(x_1, y_2) \ne b$ or $f(x_2, y_1) \ne b$.
\end{definition}

\begin{theorem}[Fooling-Set Lower Bounds]
Let $F$ be a $b$-fooling set for $f$ and let $p$ compute $f$.
\begin{enumerate}
\item For any $b$-monochromatic cover of size $k$, $|F| \le k$ (\texttt{fooling\_le\_mono\_cover}).
\item $|F| \le \mathrm{rectCountFor}(b, p) \le 2^{\mathrm{depth}(p)}$ (\texttt{fooling\_le\_rectCountFor}, \texttt{fooling\_le\_two\_pow\_depth}).
\item $\mathrm{clog2}(|F|) \le \mathrm{depth}(p)$ and $\mathrm{floorLog2}(|F|) \le \mathrm{depth}(p)$ (\texttt{clog2\_fooling\_le\_depth}, \texttt{floorLog2\_fooling\_le\_depth}).
\item \textbf{Non-constant Sharpening:} If there exists $(x, y)$ with $f(x, y) = \neg b$, then $|F| + 1 \le 2^{\mathrm{depth}(p)}$ and $\mathrm{clog2}(|F| + 1) \le \mathrm{depth}(p)$ (\texttt{fooling\_succ\_le\_two\_pow\_depth}, \texttt{clog2\_fooling\_succ\_le\_depth}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) maps each $q \in F$ (via \texttt{Classical.choose}) to a covering rectangle $R_q$ in the cover; by \texttt{mono\_rect\_cross\_eq} and the fooling condition, this map is injective, so \texttt{length\_le\_of\_injOn} gives $|F| \le k$. Parts~(2)--(3) follow immediately from the leaf-partition theorem and \texttt{clog2\_le\_of\_le\_two\_pow}. For~(4), the $(\neg b)$-witness must lie in at least one $(\neg b)$-labeled leaf rectangle, contributing at least~$1$ to $\mathrm{rectCountFor}(\neg b, p)$.
\end{proof}

We apply this framework to three canonical functions on $\mathrm{BVec}(n) \times \mathrm{BVec}(n)$:
\begin{itemize}
\item \textbf{Equality} $\mathrm{EQ}_n(x, y) := [x = y]$ (\texttt{eqFn}), using the diagonal $1$-fooling set $\{(x, x)\}$ of size $2^n$ (\texttt{diagFooling}, \texttt{eq\_isFoolingSet}) and witness $(0^n, e_0)$.
\item \textbf{Greater-Than} $\mathrm{GT}_n(x, y) := [\mathrm{val}(y) < \mathrm{val}(x)]$ (\texttt{gtFn}), using the same diagonal set as a $0$-fooling set (\texttt{gt\_isFoolingSet}) and witness $(e_0, 0^n)$.
\item \textbf{Set Disjointness} $\mathrm{DISJ}_n(x, y) := [\forall i,\, \neg(x_i \land y_i)]$ (\texttt{disjFn}), using the complement $1$-fooling set $\{(x, \overline{x})\}$ of size $2^n$ (\texttt{disjFooling}, \texttt{disj\_isFoolingSet}) and witness $(e_0, e_0)$.
\end{itemize}

\begin{theorem}[Exact Complexities of $\mathrm{EQ}_n$, $\mathrm{GT}_n$, and $\mathrm{DISJ}_n$]
For every $n \ge 1$ and each $f \in \{\mathrm{EQ}_n, \mathrm{GT}_n, \mathrm{DISJ}_n\}$:
\begin{enumerate}
\item There exists a deterministic protocol of depth $n + 1$ computing $f$, and every deterministic protocol computing $f$ has depth at least $n + 1$ (\texttt{eq\_exact\_cc}, \texttt{gt\_exact\_cc}, \texttt{disj\_exact\_cc}).
\item For all $n \ge 0$, there exists an $n$-bit one-way protocol computing $f$, and every one-way protocol computing $f$ sends at least $n$ bits (\texttt{eq\_oneWay\_exact}, \texttt{gt\_oneWay\_exact}, \texttt{disj\_oneWay\_exact}).
\end{enumerate}
For $n = 0$, each function has a trivial $0$-bit protocol (\texttt{eq\_zero\_cc}, \texttt{gt\_zero\_cc}, \texttt{disj\_zero\_cc}).
\end{theorem}

\section{The \texorpdfstring{$\mathbb{F}_2$}{F2}-Rank Method, Lindsey's Lemma, and Inner Product mod~2}

We say that $f : X \times Y \to \mathrm{Bool}$ has $\mathbb{F}_2$-rank at most $r$ (\texttt{HasF2RankLe f r}) if there exist $u_i : X \to \mathrm{Bool}$ and $v_i : Y \to \mathrm{Bool}$ ($i \in \mathrm{Fin}\,r$) such that
\[
f(x, y) = \bigoplus_{i=0}^{r-1} \bigl(u_i(x) \land v_i(y)\bigr) \qquad \forall x \in X,\; y \in Y.
\]
Defining linear independence \texttt{LinIndepF2} and span membership \texttt{InSpanF2} over $\mathbb{F}_2$, we prove a completely self-contained finite Steinitz exchange lemma using a custom order-preserving index-skipping map \texttt{finSuccAbove}.

\begin{lemma}[Finite Steinitz Exchange over $\mathbb{F}_2$]
If $s$ linearly independent functions $u_0, \dots, u_{s-1} : Y \to \mathrm{Bool}$ each lie in the $\mathbb{F}_2$-span of $r$ functions $v_0, \dots, v_{r-1} : Y \to \mathrm{Bool}$, then $s \le r$ (\texttt{card\_le\_of\_linIndep\_in\_span}).
\end{lemma}

\begin{theorem}[$\mathbb{F}_2$-Rank Lower Bound]
Let $p$ be a deterministic protocol computing $f$.
\begin{enumerate}
\item $f$ has $\mathbb{F}_2$-rank at most $\mathrm{rectCountTrue}(p)$ (\texttt{protocol\_hasF2RankLe\_rectCountTrue}), because the $1$-monochromatic leaf rectangles are pairwise disjoint and therefore sum in $\mathbb{F}_2$ to $f$.
\item If $f$ has $s$ linearly independent rows over $\mathbb{F}_2$, then $s \le \mathrm{rectCountTrue}(p) \le 2^{\mathrm{depth}(p)}$ and $\mathrm{clog2}(s) \le \mathrm{depth}(p)$ (\texttt{f2\_rank\_le\_rectCountTrue}, \texttt{f2\_rank\_le\_two\_pow\_depth}, \texttt{clog2\_f2\_rank\_le\_depth}).
\end{enumerate}
\end{theorem}

As applications, we prove that both $\mathrm{EQ}_n$ (identity matrix) and $\mathrm{DISJ}_n$ (lower triangular matrix with ones on the diagonal when rows are sorted by \texttt{bvecToNat} and columns are complemented) have $2^n$ linearly independent rows over $\mathbb{F}_2$ (\texttt{eq\_f2\_full\_rank}, \texttt{disj\_f2\_full\_rank}).

By contrast, Inner Product modulo~2, $\mathrm{IP}_n(x, y) := x \cdot y$ (\texttt{ipFn}), decomposes directly as a sum of $n$ rank-1 products, so $\mathrm{rank}_{\mathbb{F}_2}(\mathrm{IP}_n) \le n$ (\texttt{ip\_hasF2RankLe})---an exponential gap from $2^n$. Nevertheless, character orthogonality and Cauchy--Schwarz yield the tight monochromatic rectangle bound \cite{chor1988}:

\begin{lemma}[Lindsey's Lemma for $\mathrm{IP}_n$]
For any duplicate-free lists $A, B \subseteq \mathrm{BVec}(n)$ and any bit $c \in \mathrm{Bool}$, if $a \cdot b = c$ for all $a \in A$ and $b \in B$, then
\[
|A| \cdot |B| \le 2^n \qquad (\texttt{ip\_mono\_rect\_bound}).
\]
\end{lemma}
\begin{proof}
Define $g(a) := \sum_{b \in B} \chi(a \cdot b)$. Using \texttt{bvec\_char\_orthog} and \texttt{listSumInt\_swap}, we prove the Parseval identity $\sum_{a \in \{0,1\}^n} g(a)^2 = 2^n |B|$ (\texttt{ip\_char\_sum\_sq}). On the monochromatic rectangle $A \times B$, $\sum_{a \in A} g(a) = |A||B|\chi(c)$, so Cauchy--Schwarz and subset monotonicity give
\[
(|A||B|)^2 \le |A| \sum_{a \in A} g(a)^2 \le |A| \sum_{a \in \{0,1\}^n} g(a)^2 = |A||B| \cdot 2^n.
\]
Canceling $|A||B| > 0$ (handling the empty cases separately) concludes the proof.
\end{proof}

\begin{theorem}[Exact Complexity of $\mathrm{IP}_n$]
For every $n \ge 1$, there exists a deterministic protocol of depth $n + 1$ computing $\mathrm{IP}_n$, and every deterministic protocol computing $\mathrm{IP}_n$ has depth at least $n + 1$ (\texttt{ip\_lower\_bound}, \texttt{ip\_exact\_cc}).
\end{theorem}
\begin{proof}
By \texttt{bvec\_char\_orthog}, every nonzero row $x$ of $\mathrm{IP}_n$ has exactly $2^{n-1}$ ones and the zero row has none, so $\mathrm{IP}_n$ has exactly $(2^n - 1)2^{n-1}$ one-entries (\texttt{ip\_true\_count}) and $(2^n + 1)2^{n-1}$ zero-entries. By Lindsey's lemma, each monochromatic rectangle covers at most $2^n$ pairs (\texttt{rect\_cover\_count\_le}). Thus $R_1 \ge \lceil (2^n - 1)/2 \rceil = 2^{n-1}$ and $R_0 \ge \lceil (2^n + 1)/2 \rceil = 2^{n-1} + 1$, giving $2^n + 1 \le R_0 + R_1 \le 2^{\mathrm{depth}(p)}$ and hence $\mathrm{depth}(p) \ge \mathrm{clog2}(2^n + 1) = n + 1$.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{CommComplexity.lean} (2{,}366 lines, 104{,}383 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Across the 44 audited declarations recorded verbatim in \texttt{anc/verification.log}:
\begin{itemize}
\item \textbf{1 declaration} uses no axioms at all (\texttt{ip\_hasF2RankLe});
\item \textbf{3 declarations} use only \texttt{[propext, Quot.sound]};
\item \textbf{40 declarations} use the standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}.
\end{itemize}
Table~\ref{tab:axioms} lists all 44 audited declarations and their exact kernel axiom dependencies.

\begin{table}[htbp]
\centering
\tiny
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}ll@{}}
\toprule
Lean Declaration (in namespace \texttt{CommComplexity}) & Verified Axioms \\
\midrule
\texttt{ip\_hasF2RankLe} & (none) \\
\texttt{Protocol.leavesIn\_pairwise\_disjoint} & \texttt{propext, Quot.sound} \\
\texttt{protocol\_induces\_rect\_partition} & \texttt{propext, Quot.sound} \\
\texttt{eq\_isFoolingSet} & \texttt{propext, Quot.sound} \\
\texttt{le\_two\_pow\_clog2} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{clog2\_le\_of\_le\_two\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{clog2\_two\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{clog2\_two\_pow\_succ} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{floorLog2\_le\_of\_le\_two\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{bvec\_char\_orthog} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{Protocol.leafCount\_le\_two\_pow\_depth} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{rect\_partition\_lower\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{clog2\_rect\_partition\_lower\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{rect\_covers\_lower\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{universalProtocol\_computes} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{universalProtocol\_depth} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{oneWay\_distinct\_rows\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fooling\_le\_mono\_cover} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fooling\_le\_rectCountFor} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fooling\_le\_two\_pow\_depth} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{clog2\_fooling\_le\_depth} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{floorLog2\_fooling\_le\_depth} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fooling\_succ\_le\_two\_pow\_depth} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{clog2\_fooling\_succ\_le\_depth} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{eq\_lower\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{eq\_exact\_cc} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{eq\_oneWay\_exact} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{gt\_isFoolingSet} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{gt\_lower\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{gt\_exact\_cc} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{gt\_oneWay\_exact} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{disj\_isFoolingSet} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{disj\_lower\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{disj\_exact\_cc} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{disj\_oneWay\_exact} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{card\_le\_of\_linIndep\_in\_span} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{protocol\_hasF2RankLe\_rectCountTrue} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{f2\_rank\_le\_rectCountTrue} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{f2\_rank\_le\_two\_pow\_depth} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{eq\_f2\_full\_rank} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{disj\_f2\_full\_rank} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{ip\_mono\_rect\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{ip\_lower\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{ip\_exact\_cc} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 44-declaration Lean~4.37.1 kernel axiom audit of \texttt{CommComplexity.lean} (verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization (\texttt{CommComplexity.lean}) and this LaTeX manuscript (\texttt{main.tex}) were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full transcript in \texttt{anc/verification.log}).

\end{document}